\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,lmodern,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Exact zero sets of auxiliary functions for sphere packing},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\M}{\mathcal M}
\newcommand{\N}{\mathcal N}
\newcommand{\Sch}{\mathcal S}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\iu}{\mathrm{i}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\dist}{dist}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}
\raggedbottom
\title[Exact zero sets for sphere packing]{Exact zero sets of auxiliary functions\\ for sphere packing}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu 610064, China}
\begin{abstract}
We prove Conjecture 8.1 of Cohn and Elkies. Let \(\Lambda\) be the triangular lattice, \(E_8\), or the Leech lattice, scaled to covolume one. We construct a sharp radial Schwartz auxiliary function \(f\) such that \(f\) and \(\widehat f\) vanish precisely at the nonzero vector lengths of \(\Lambda\). In the plane we extend OpenAI's interpolation scheme to bounded data after dividing out a Gaussian. The resulting perturbation removes all extra zeros and gives Gaussian-weighted lower bounds in terms of the distance to the nearest shell. In dimension \(24\) we prove positivity inside the first shell using a Laplace transform and a spherical mean. Every positive tempered measure attaining equality in the normalized planar bound is a unique probability average of rotated triangular lattice measures, with angles taken modulo \(\pi/3\). We bound the weighted errors in shell masses and first moments linearly in the deficit and show that this order is sharp.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A sharp Cohn--Elkies bound for a lattice packing forces zeros of the auxiliary function on the nonzero lattice vectors and zeros of its Fourier transform on the nonzero dual vectors. This follows from equality in Poisson summation. Cohn and Elkies asked whether, in dimensions \(2\), \(8\), and \(24\), one can avoid every other zero \cite[Conjecture~8.1, p.~706]{CE}.

We use the Fourier transform
\[
 \widehat f(\xi)=\int_{\R^d}f(x)e^{-2\pi\iu x\cdot\xi}\dd x
\]
and write \(f(r)\) for the radial profile of a radial function. Let \(\Lambda_d\) be the triangular lattice, \(E_8\), or the Leech lattice for \(d=2,8,24\), respectively, scaled to covolume one. Write
\[
 L_d=\{|\lambda|:0\ne\lambda\in\Lambda_d\},\qquad r_d=\min L_d.
\]
Each of these lattices is isometric to its dual.

\begin{mainthm}\label{thm:A}
For each \(d\in\{2,8,24\}\) there is a real radial function \(f\in\Sch(\R^d)\) such that
\[
 \begin{gathered}
 f(0)=\widehat f(0)=1,\qquad
 f(r)\le0\quad(r\ge r_d),\qquad \widehat f(r)\ge0\quad(r\ge0),\\
 \{r\ge0:f(r)=0\}=\{r\ge0:\widehat f(r)=0\}=L_d.
 \end{gathered}
\]
In particular, \(f(r)>0\) for \(0\le r<r_d\).
\end{mainthm}

By \cite[Theorem~3.2]{CE} the resulting upper bound on the center density is \((r_d/2)^d\), attained by \(\Lambda_d\). The restriction on zeros is stronger than what is needed for uniqueness among periodic packings \cite[p.~708]{CE}.

The planar function of OpenAI \cite{OAI} gives the sharp density bound. Its zeros include radii absent from the triangular lattice. For instance, after scaling squared radii by \(\sqrt3/2\), both profiles vanish at \(15\), whereas \(15\) is not of the form \(j^2+jk+k^2\). We perturb the two profiles in opposite directions at every such node. A bounded interpolation operator gives uniform control between nodes. Inside the first shell, strict positivity follows from Poisson summation on translated lattices and a bound for the Fourier transform of circle measure.

In dimension \(8\) we apply Viazovska's theorems \cite{V}. In dimension \(24\) we use the function of Cohn, Kumar, Miller, Radchenko, and Viazovska \cite{CKMRV}. We prove its positivity inside the first shell by estimating a Laplace transform and a spherical mean. In the plane the exact zero sets also determine the support of extremal measures. Theorem~\ref{thm:B} classifies them without assuming rotation invariance. Theorem~\ref{thm:C} gives a quantitative estimate for their radial distributions near equality.

\section{Planar Fourier interpolation}\label{sec:plane}

\subsection{Shells and interpolation nodes}
Identify \(\R^2\) with \(\C\), and put
\[
 b=\frac{\sqrt3}{2},\qquad h=\frac25,\qquad
 \Lambda=\Lambda_2=b^{-1/2}(\Z+e^{\pi\iu/3}\Z).
\]
Thus \(\Lambda^*=\iu\Lambda\) and \(r_2=b^{-1/2}\). In both the spatial and frequency variables we use the coordinate \(s=b|x|^2\) and the weight \(w(s)=e^{-\pi hs}\). A prime on a function of \(s\) denotes differentiation in this coordinate. Set
\[
 \begin{aligned}
 \M&=\{j^2+jk+k^2:j,k\in\Z\}\setminus\{0\},\\
 A&=\{0,1,3,4,7,9\},\qquad \N=(12\Z+A)\cap(0,\infty).
 \end{aligned}
\]
The shells of \(\Lambda\) and \(\Lambda^*\) correspond to \(\M\). The quadratic form is congruent to \((j-k)^2\) modulo \(3\) and is odd unless both \(j,k\) are even. Thus \(\M\subset\N\). If \(5\mid j^2+jk+k^2\), then \((2j+k)^2\equiv2k^2\pmod5\), so \(5\mid j,k\). This proves \(15\in\N\setminus\M\).

\subsection{The initial function}
We use the covolume-one coordinates of \cite[\S\S2--5]{OAI}, before the final dilation. Put
\[
 P(s)=\prod_{a\in A}\left(2\sin\frac{\pi(s-a)}{12}\right)^2,\qquad
 P(n+u)=Q_nu^2(1+D_nu+O(u^2))
\]
for \(n\in\N\). The sequences \(Q_n,D_n\) are \(12\)-periodic and \(Q_n>0\).

Let \(F_0\) be the real radial Schwartz function of \cite[(2.22)--(2.24), Proposition~3.4]{OAI}. Write
\[
 F_0(x)=w(s)H_1(s),\qquad \widehat F_0(x)=w(s)H_2(s).
\]
Both \(H_i\) vanish to order two at all \(n\in\N\), except that \(H_1'(1)=-Q_1\) at its simple zero \(1\). Also \(F_0(0)=\widehat F_0(0)=6Q_1w(1)\). Let \(\sigma_1=-1,\ \sigma_2=1\) and \(c_0=0.004\). For a nearest node \(m\in\N\) to \(s\) we have
\begin{equation}\label{eq:base}
 \sigma_i H_i(s)\ge c_0(s-m)^2
 \quad\begin{cases}
 s\ge 1 & (i=1),\\
 s\ge 1/2 & (i=2).
 \end{cases}
\end{equation}
Moreover \(H_2(s)\ge0.735\) on \([0,1/2]\). Indeed, on \([1,2]\) the bound for \(-H_1\) is \(0.168(s-1)\), which dominates \(c_0(s-1)^2\). The other nonconstant bounds are quadratic, with coefficient at least \(0.006\) up to \(s=41.5\) and \(0.00448\) thereafter. These estimates follow from \cite[(4.10), (4.15), Proposition~4.3 and (5.3)]{OAI}.

\subsection{Summable data}
For a smooth profile \(p\) we use the following notation, with \(K_p\) defined whenever \(q_p\) is Schwartz.
\[
 \begin{gathered}
 q_p(x)=w(s)p(s),\qquad K_p(s)=w(s)^{-1}\widehat{q_p}(x),\\
 Jp=\left(\frac{p(n)}{Q_n},\frac{p'(n)-D_np(n)}{Q_n}\right)_{n\in\N}.
 \end{gathered}
\]
For \(a=(c_n,d_n)_{n\in\N}\) in \(X=\ell^1(\N;\R^2)\), with norm \(\sum_n(|c_n|+|d_n|)\), set
\[
 p_a(s)=P(s)\sum_{n\in\N}\left(\frac{c_n}{(s-n)^2}+\frac{d_n}{s-n}\right).
\]
The singularities are removable, and \(Jp_a=a\). For the perturbations we set the two coefficients at \(0\) and the free constant in \cite[\S2.1]{OAI} equal to zero. For \(F_0\) the free constants in \cite[(2.22)]{OAI} are \(-0.013\) and \(0.017\).

Let \(Sa=-JK_{p_a}\), as in \cite[(3.1)]{OAI}. By \cite[Lemma~3.3, (3.12)]{OAI}, \(I\pm S\) have bounded inverses on \(X\), of norm at most \(2540\). We also use \cite[Lemma~2.1, Proposition~2.2, (2.19)--(2.20)]{OAI}. They give \(q_{p_a}\in\Sch(\R^2)\) and, for \(j\ge0\) and \(s\ge0\),
\[
 |p_a^{(j)}(s)|+e^{26\pi s/435}|K_{p_a}^{(j)}(s)|\le C_j\norm a_1 .
\]
Indeed, the spectral measure representing \(p_a\) is supported on \([-1,1]\) and has total variation \(O(\norm a_1)\). For these frequencies the imaginary part of the transformed phase parameter is at least \(26/435\).

\begin{corollary}\label{cor:sum}
Given \(d_1,d_2\in X\), there is a real radial Schwartz function \(\phi\) such that \(\phi(x)=w(s)U_1(s)\) and \(\widehat\phi(x)=w(s)U_2(s)\) with \(JU_i=d_i\). It can be chosen linearly in the data, with
\[
 \sup_{s\ge0}|U_i^{(j)}(s)|\le C_j(\norm{d_1}_1+\norm{d_2}_1)\qquad(j\ge0).
\]
\end{corollary}

\begin{proof}
Put \(\phi=q_{p_{a_1}}+\widehat{q_{p_{a_2}}}\). Since \(\widehat{\widehat q}=q\) for even Schwartz functions, the two profiles after division by \(w\) are \(p_{a_1}+K_{p_{a_2}}\) and \(p_{a_2}+K_{p_{a_1}}\). Prescribing their \(J\)-data to be \(d_1,d_2\) amounts to solving
\begin{equation}\label{eq:coupled}
 a_1-Sa_2=d_1,\qquad a_2-Sa_1=d_2 .
\end{equation}
Thus \(a_1\pm a_2=(I\mp S)^{-1}(d_1\pm d_2)\). This determines the two coefficient lists uniquely and gives \(\sum_i\norm{a_i}_1\le C\sum_i\norm{d_i}_1\). The derivative estimates above now give the stated bounds.
\end{proof}

\subsection{Bounded data}
We first interpolate separately in the two variables. A small increase in exponential type makes the interpolation series absolutely summable for bounded data. The Fourier transform still decays fast enough to correct the resulting errors by \eqref{eq:coupled}.

\begin{lemma}\label{lem:interp}
Let \((u_{i,n},v_{i,n})\), \(i=1,2,\ n\in\N\), be real data with all entries bounded in absolute value by \(M\). There is a real radial \(\phi\in\Sch(\R^2)\), depending linearly on the data, such that, on writing \(\phi(x)=w(s)U_1(s)\) and \(\widehat\phi(x)=w(s)U_2(s)\), we have
\begin{equation}\label{eq:interpolate}
 U_i(n)=u_{i,n},\qquad U_i'(n)=v_{i,n},\qquad
 \sup_{s\ge0}|U_i^{(j)}(s)|\le C_j M\quad(j\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Suppress the index \(i\). Set \(W(z)=(\sin(\pi z/100)/(\pi z/100))^2\), with \(W(0)=1\), and let
\[
 p(z)=\sum_{n\in\N}\frac{P(z)W(z-n)}{Q_n}
 \left(\frac{u_n}{(z-n)^2}+\frac{v_n-D_nu_n}{z-n}\right).
\]
For \(L=1.02\) the \(n\)th summand is bounded in modulus by
\[
 CM e^{\pi L|\operatorname{Im}z|}(1+|z-n|)^{-3}.
\]
For \(|z-n|\le1\) this follows from periodicity and removal of the singularity. Otherwise use the type \(\pi\) of \(P\) and the two powers of \(z-n\) in the denominator of \(W\). The series converges locally uniformly to an entire function. Since \(W'(0)=0\), expansion at a node gives \(p(n)=u_n,\ p'(n)=v_n\). The uniform bound on \(\sum_{n\in\Z}(1+|\operatorname{Re}z-n|)^{-3}\) gives
\[
 |p(z)|\le CM e^{\pi L|\operatorname{Im}z|}.
\]
Cauchy's estimates bound all real derivatives by \(C_jM\), so \(q_p\) is Schwartz.

To show that \(JK_p\in X\), evaluate \(\widehat{q_p}\) at \((R,0)\), \(R\ge0\). After differentiating \(j\) times in \(R\), shift the first integration variable to \(x_1-\iu y\), \(y\ge0\), using the holomorphic extension \(s=b((x_1-\iu y)^2+x_2^2)\). On a strip of fixed height the Gaussian dominates the growth of \(p\) and the polynomial from differentiation. The vertical integrals therefore tend to zero. The exponential factor in the absolute bound is
\[
 \exp\big(-\pi bh|x|^2+\pi bhy^2+2\pi bLy|x_1|-2\pi Ry\big).
\]
Completing the square on each half-line in \(x_1\) gives
\[
 |\partial_R^j\widehat{q_p}(R,0)|
 \le C_j M(1+y)^j \exp\big(\pi b(h+L^2/h)y^2-2\pi Ry\big).
\]
Take \(y=R/[b(h+L^2/h)]\). After division by \(w(bR^2)\), the exponential is \(e^{-\gamma s}\), where
\[
 \gamma=\pi h\left(\frac1{b^2(h^2+L^2)}-1\right)>0
 \quad\text{since}\quad h^2+L^2<4/3.
\]
For \(s\ge1\), repeated use of \(\partial_s=(2bR)^{-1}\partial_R\) and the product rule yields \(|K_p^{(j)}(s)|\le C_j M e^{-\gamma s/2}\). Near \(s=0\), the Fourier integral defines an even entire function of \(R\), bounded by \(C M\) on \(|R|\le 2/\sqrt b\). Its even power series defines a holomorphic function of \(s\) bounded by \(CM\) on \(|s|\le4\). Multiplication by \(e^{\pi hs}\) and Cauchy's estimates give the required bounds on \([0,1]\). In particular \(\norm{JK_p}_1\le CM\).

Construct \(p_1,p_2\) in this way. In \(q_{p_1}+\widehat{q_{p_2}}\) the errors in the two \(J\)-data are \(JK_{p_2}\) and \(JK_{p_1}\). Add the correction from \eqref{eq:coupled} with data \(-JK_{p_2},-JK_{p_1}\). Its derivative bounds and the preceding estimates prove \eqref{eq:interpolate}.
\end{proof}

\section{The exact zero sets in the plane}\label{sec:2d}

\subsection{Removal of the extra zeros}\label{sec:lift}
In Lemma~\ref{lem:interp} take
\[
 u_{i,n}=\sigma_i\ind_{\N\setminus\M}(n),\qquad v_{i,n}=0 .
\]
Let \(F=F_0+\eps\phi\). Its two profiles divided by \(w\) are \(H_i+\eps U_i\). For \(s\) in the respective ranges of \eqref{eq:base}, Taylor's formula at a nearest \(m\in\N\) gives
\begin{equation}\label{eq:lift}
 \sigma_i(H_i+\eps U_i)(s)\ge
 (c_0-\eps C_2/2)(s-m)^2+\eps\ind_{\N\setminus\M}(m).
\end{equation}
Choose \(\eps>0\) so that \(\eps C_2\le c_0\) and \(\eps C_0\le0.735/2\). The second condition keeps \(H_2+\eps U_2\) positive on \([0,1/2]\). By \eqref{eq:lift}, the zeros in each sign range are precisely the nodes in \(\M\). At these nodes the derivative is unchanged for the profiles divided by \(w\), so the simple zero at \(1\) of the first profile remains simple. At every other retained zero the first derivative vanishes, and \eqref{eq:lift} forces a nonzero second derivative.

Poisson summation on \(\Lambda\) gives \(F(0)=\widehat F(0)>0\), since both sums vanish off the origin. Put \(f=F/F(0)\) and
\[
 D(s)=\min\{1,\dist(s,\M)\}.
\]
For some \(c>0\) we have
\[
 -f(x)\ge c\,w(s)D(s)^2\quad(s\ge1),\qquad
 \widehat f(x)\ge c\,w(s)D(s)^2\quad(s\ge0).
\]
Indeed, if \(m\in\M\), then \(|s-m|=\dist(s,\M)\). Otherwise the last term of \eqref{eq:lift} gives a constant lower bound. For \(\widehat f\) on \([0,1/2]\) use the positive lower bound above.

For the zero sets alone one can replace \(u_{i,n}\) by \(2^{-n}u_{i,n}\). The resulting \(J\)-data belong to \(X\) by periodicity of \(Q_n,D_n\), so \eqref{eq:coupled} suffices. The last term in \eqref{eq:lift} then acquires the factor \(2^{-m}\), which preserves strictness at each extra node. The uniform bound for the original choice of data will be used in Theorem~\ref{thm:C}.

\subsection{Positivity inside the first shell}
We rescale the triangular lattice so that the nearest neighbors lie on the unit circle. Write \(J_j\) for the Bessel function of the first kind of order \(j\).

\begin{lemma}\label{lem:interior}
Let \(\Lambda'=\Z+e^{\pi\iu/3}\Z\). Suppose \(g\in\Sch(\R^2)\) is real and radial, \(g(0)=1,\ \widehat g(0)=b,\ \widehat g\ge0\), and \(g(r)\le0\) for \(r\ge1\). If \(g\) and \(\widehat g\) vanish at the nonzero vectors of \(\Lambda'\) and \((\Lambda')^*\), respectively, then \(g(r)>0\) for \(0\le r<1\).
\end{lemma}

\begin{proof}
For \(1/\sqrt3\le r<1\), every vector of \(r\Lambda'\) beyond the first shell has length at least \(1\). Poisson summation and \(\widehat g\ge0\) give
\[
 1+6g(r)\ge\sum_{\lambda\in\Lambda'}g(r\lambda)
 =\frac1{br^2}\sum_{\xi\in(\Lambda')^*}\widehat g(\xi/r)
 \ge r^{-2}>1.
\]
For \(0<r\le1/\sqrt3\) take \(x=re^{\pi\iu/6}\). The only lattice points at distance less than \(1\) from \(x\) are \(0,1,e^{\pi\iu/3}\). The other four nearest neighbors make angles of at least \(\pi/2\) with \(x\), and the remaining distances are at least \(\sqrt3-r\ge2/\sqrt3\). Put
\[
 d=|x-1|=|x-e^{\pi\iu/3}|=\sqrt{1-\sqrt3r+r^2}.
\]
Then \(r\le d\) and \(1/\sqrt3\le d\le1\). The nonzero dual terms vanish in the translated Poisson formula, so
\begin{equation}\label{eq:translated}
 1=\sum_{\lambda\in\Lambda'}g(x-\lambda)\le g(r)+2g(d).
\end{equation}

By radial Fourier inversion, \(g(a)=\int_0^\infty J_0(at)\dd\mu(t)\), where \(\mu\) is the pushforward of \(\widehat g(\xi)\dd\xi\) under \(t=2\pi|\xi|\). It is a probability measure since \(g(0)=1\). We claim that
\begin{equation}\label{eq:bessel}
 J_0(dt)-0.365J_0(rt)-0.14J_0(t)<1/2\qquad(t\ge0).
\end{equation}
Integration and \(g(1)=0\) give \(2g(d)<1+0.73g(r)\). Thus \eqref{eq:translated} implies \(1<1+1.73g(r)\).

To prove \eqref{eq:bessel}, we use the following values, each with absolute error less than \(10^{-5}\).
\[
\begin{array}{c|rr}
 x & J_0(x)&J_1(x)\\ \hline
 2&0.22389&0.57672\\
 7/2&-0.38013&0.13738\\
 6&0.15065&-0.27668\\
 13/2&0.26009&-0.15384
\end{array}
\]
For each entry take \(k=0,\ldots,20\) in the series
\[
 J_j(x)=\sum_{k\ge0}\frac{(-1)^k(x/2)^{2k+j}}{k!(k+j)!}.
\]
The tail alternates with decreasing magnitudes, so its first term bounds the error in the partial sum. All finite decimals in the estimates are rational numbers.

The function \(u(x)=\sqrt x J_1(x)\) solves
\(u''+(1-3/(4x^2))u=0\). On an interval \((a,b')\) between consecutive zeros, integration by parts and the Dirichlet Poincar\'e inequality yield
\[
 \frac{\pi^2}{(b'-a)^2}\int_a^{b'}u^2
 \le\int_a^{b'}(u')^2
 =\int_a^{b'}\left(1-\frac3{4x^2}\right)u^2
 <\int_a^{b'}u^2.
\]
This applies also at \(a=0\), since \(u=O(x^{3/2})\) and \(u'=O(x^{1/2})\). Thus the spacing exceeds \(\pi\), and every positive zero is simple by uniqueness for the differential equation. Since \(J_1\) is positive near \(0\) and at \(7/2\), it has no zero in \((0,7/2]\). There is exactly one in \((7/2,13/2]\), and it lies below \(6\).

Now \(J_0'=-J_1\), and \((J_0^2+J_1^2)'=-2J_1^2/x\). The table bounds the square root of this sum of squares by \(0.405,0.316,0.303\) at \(7/2,6,13/2\), respectively. Up to \(13/2\), \(J_0\) decreases and then increases. Using the endpoint values on each interval and the amplitude bounds thereafter gives
\[
 \begin{aligned}
 J_0(x)&\ge-0.405 && (x\ge0),&
 J_0(x)&\le0.225 &&(2\le x\le6),\\
 J_0(x)&\le0.303 &&(x\ge2),&
 |J_0(x)|&\le0.316 &&(x\ge6).
 \end{aligned}
\]

If \(dt\le2\), then \(J_0(rt)\ge J_0(dt)\). The alternating series gives
\[
 J_0(dt)\le 1-(dt)^2/4+(dt)^4/64
 \le 1-3(dt)^2/16\le 1-t^2/16.
\]
Averaging \(\cos(t\cos\theta)\ge1-t^2\cos^2\theta/2\) gives \(J_0(t)\ge1-t^2/4\). Hence the left side of \eqref{eq:bessel} is at most \(0.495-3t^2/640\). If \(dt\ge2\) and \(t\le6\), it is at most \(0.225+0.505\cdot0.405<1/2\). For \(dt\ge2\) and \(t\ge6\), it is at most \(0.303+0.365\cdot0.405+0.14\cdot0.316<1/2\). This proves \eqref{eq:bessel}.
\end{proof}

Apply Lemma~\ref{lem:interior} to \(g(x)=f(x/\sqrt b)\). Indeed, \(\Lambda'=\sqrt b\,\Lambda\) and \(\widehat g(\xi)=b\widehat f(\sqrt b\,\xi)\), so all hypotheses follow from the construction above. This proves Theorem~\ref{thm:A} in the plane.

\section{Dimensions eight and twenty-four}\label{sec:high}

\subsection{Lattice lengths and dimension eight}
The nonzero vector lengths are
\[
 L_8=\{\sqrt{2n}:n\in\Z,\ n\ge1\},\qquad
 L_{24}=\{\sqrt{2n}:n\in\Z,\ n\ge2\}
\]
as recalled in \cite[\S1]{Universal}. Indeed, with \(q=e^{2\pi\iu z}\), the theta series \(\sum_{\lambda}q^{|\lambda|^2/2}\) of these even unimodular lattices are modular forms of weights \(4\) and \(12\) for \(\mathrm{SL}_2(\Z)\). Since \(M_4=\C E_4\) and \(S_{12}=\C\Delta\), the constant terms and the absence of vectors of squared length \(2\) in the Leech lattice give \(E_4\) and \(E_{12}-(65520/691)\Delta\), respectively. Here \(E_j\) is the normalized Eisenstein series and \(\Delta=\sum_{n\ge1}\tau(n)q^n\). Writing \(\sigma_j(n)=\sum_{a\mid n}a^j\), the two shell counts are
\[
 240\sigma_3(n),\qquad \frac{65520}{691}\big(\sigma_{11}(n)-\tau(n)\big).
\]
For \(n\ge2\), Deligne's bound \cite{Deligne} gives \(|\tau(n)|\le d(n)n^{11/2}\le n^{13/2}<n^{11}\), where \(d(n)\) counts the positive divisors.

Viazovska \cite[Theorems~3 and~4]{V} gives a real radial Schwartz function with the normalization and signs of Theorem~\ref{thm:A} in dimension \(8\). Both profiles are nonzero whenever \(r^2\) is not a positive even integer. Poisson summation on the self-dual lattice \(E_8\) gives
\[
 \sum_{0\ne\lambda\in E_8}f(\lambda)
 =\sum_{0\ne\lambda\in E_8}\widehat f(\lambda).
\]
The left summands are nonpositive and the right summands nonnegative, so every summand is zero. Continuity and \(f(0)=1\) give positivity for \(0\le r<\sqrt2\).

\subsection{The Leech lattice function}
Let \(f\) be the function of \cite[\S4]{CKMRV}, and put
\[
 u=r^2,\qquad S(u)=\sin^2(\pi u/2),\qquad \psi(t)=\psi_I(\iu t)
\]
in the notation of that paper. The function is real, radial and Schwartz, with \(f(0)=\widehat f(0)=1\). Both profiles vanish at \(r\in L_{24}\), both equal \(1/156\) at \(r=\sqrt2\), and \(f(r)<0\) for \(r>2\) outside \(L_{24}\).

By \cite[(3.5) and \S4]{CKMRV}, the Fourier eigencomponent of eigenvalue \(-1\) gives
\begin{equation}\label{eq:diff}
 f(r)-\widehat f(r)=-\frac{S(u)}{32760\pi}\mathcal L(u),\qquad
 \mathcal L(u)=\int_0^\infty\psi(t)e^{-\pi ut}\dd t\quad(u>4).
\end{equation}
For \(\operatorname{Re}u>0\) the meromorphic continuation is
\[
 \begin{aligned}
 \mathcal L(u)={}&
 \frac{2}{\pi(u-4)}-\frac{464}{\pi(u-2)}+\frac{172128}{\pi u}\\
 &+\int_0^\infty
 \big(\psi(t)-2e^{4\pi t}+464e^{2\pi t}-172128\big)e^{-\pi ut}\dd t .
 \end{aligned}
\]
Indeed, the expression in parentheses is \(O(e^{-\pi t})\) at infinity and bounded near zero by \cite[(3.1)--(3.4)]{CKMRV}. The poles of \(\mathcal L\) at \(2,4\) are simple. The product \(S\mathcal L\) extends across them, and \eqref{eq:diff} holds with this extension for all \(u>0\).

For \(u>2\), \cite[(4.2)--(4.5), pp.~1028--1029]{CKMRV} gives
\[
 \widehat f(r)=S(u)\int_0^\infty B(t)e^{-\pi ut}\dd t,\qquad B(t)\ge0.
\]
With \(B_1(t)=(t/39-10/(117\pi))e^{2\pi t}\), the same source gives \(B(t)\ge B_1(t)\) for \(t\ge1\) and \(B(t)-B_1(t)=O(t)\) at infinity. In particular \(B\) is positive for large \(t\), so the only zeros for \(u>2\) are \(4,6,\ldots\). Subtract \(B_1\) on \([1,\infty)\). The two integrals with kernels \(B\) on \((0,1)\) and \(B-B_1\) on \([1,\infty)\) converge and are nonnegative for every real \(u>0\). Continuing the explicit integral of \(B_1\) gives, for \(0<u<2\) and \(v=2-u\),
\begin{equation}\label{eq:freq}
 \widehat f(r)\ge S(u)\frac{e^{\pi v}\big(3+(10-3\pi)v\big)}
                                  {117\pi^2v^2}>0.
\end{equation}

\subsection{Positivity for \texorpdfstring{\(6/5\le u<4\)}{6/5 <= u < 4}}
We will use two bounds, proved in the next subsection.
\begin{equation}\label{eq:psi}
 \begin{aligned}
 \psi(t)&\le 2e^{4\pi t} &&(t>0),\\
 \psi(t)&\le 2e^{4\pi t}-464e^{2\pi t}+200000 &&(t\ge1).
 \end{aligned}
\end{equation}
For \(2<u<4\), subtracting only the leading exponential yields
\[
 \mathcal L(u)=\frac{2}{\pi(u-4)}
       +\int_0^\infty(\psi(t)-2e^{4\pi t})e^{-\pi ut}\dd t<0 .
\]
Thus \(f(r)>\widehat f(r)>0\). At \(u=2\) the value is \(1/156\).

For \(6/5\le u<2\), subtract the term \(-464e^{2\pi t}\) on \([1,\infty)\) as well. Its continued integral is \(464e^{\pi v}/(\pi v)\). By \eqref{eq:psi} the remaining integrand is nonpositive on \((0,1)\) and at most \(200000e^{-\pi ut}\) on \([1,\infty)\). Hence
\[
 \mathcal L(u)\le\frac1\pi\left(-\frac2{4-u}
       +\frac{464e^{\pi v}}{v}+\frac{200000e^{-\pi u}}{u}\right).
\]
Since \(32760/117=280\), equations \eqref{eq:diff} and \eqref{eq:freq} give
\[
 \begin{aligned}
 \frac{32760\pi^2v^2}{S(u)e^{\pi v}}\,f(r)
 &> 840-464v-\frac{200000e^{-2\pi}v^2}{u}\\
 &\ge840-464\cdot\frac45-\frac{200000(4/5)^2}{400(6/5)}>0 .
 \end{aligned}
\]

\subsection{Bounds for the theta quotients}\label{sec:theta}
For \(T\ge1\) put \(z=e^{-\pi T}<1/23\) and write
\[
 \begin{aligned}
 Y_0&=\theta_{01}(\iu T)^4,&X_0&=\theta_{10}(\iu T)^4,\\
 D_0&=\Delta(\iu T)^2=z^4\prod_{j\ge1}(1-z^{2j})^{48},&
 B_0(a,b)&=2a^2+7ab+7b^2 .
 \end{aligned}
\]
By \cite[(3.1)--(3.2)]{CKMRV},
\[
 \psi(T)=Y_0^5 B_0(Y_0,X_0)/D_0,\qquad
 -\psi_S(\iu T)=X_0^5 B_0(X_0,Y_0)/D_0 .
\]
Let
\[
 U=1-z^2,\quad Y=(1-2z+2z^4)^4,\quad X=16z,\quad
 D=(1-2z^2)^{48},\quad A_0=U^4Y .
\]
The alternating series \(1+2\sum_{j\ge1}(-1)^jz^{j^2}\) for \(\theta_{01}\) is positive and bounded above by \(1-2z+2z^4\). For \(\theta_{10}\) use \(2z^{1/4}\sum_{j\ge0}z^{j(j+1)}\le 2z^{1/4}/U\). Also \(\prod_{j\ge1}(1-z^{2j})\ge1-z^2/U\). Hence
\[
 Y_0\le Y,\qquad X_0\le X/U^4,\qquad D_0\ge z^4D/U^{48}.
\]
Since \(B_0\) has positive coefficients, these bounds yield \(z^4\psi(T)\le W/D\) and \(-\psi_S(\iu T)\le zV/D\), where
\[
 W=U^{40}Y^5B_0(A_0,X),\qquad V=16^5U^{20}B_0(X,A_0).
\]
Consider the polynomials
\[
 P_1=\frac{(2-464z^2+200000z^4)D-W}{z^4},\qquad
 P_2=9430000D-V.
\]
The first four coefficients of the numerator of \(P_1\) vanish. For \(P_j=\sum_{i=0}^n a_i z^i\), with \(n=204,96\), respectively, integer arithmetic gives
\[
 \sum_{i=0}^{\ell} a_i 23^{n-i}\binom{n-i}{\ell-i}>0
 \qquad(0\le\ell\le n).
\]
The routine \texttt{theta()} checks all \(205\) and \(97\) inequalities. The sums are the coefficients of \([23(1+x)]^n P_j(x/(23(1+x)))\). Thus \(P_j(z)>0\) for \(0\le z<1/23\), and its value at \(1/23\) is positive by the leading coefficient of the transformed polynomial.

The bound \(P_1>0\) gives the second inequality in \eqref{eq:psi}, and \(200000/23^2<464\) gives the first for \(t\ge1\). For \(0<t\le1\) take \(T=1/t\). The modular transformation in \cite[(3.2)]{CKMRV} and \(P_2>0\) give
\[
 \begin{aligned}
 e^{-4\pi t}\psi(t)&=-t^{10}e^{-4\pi t}\psi_S(\iu/t)\\
 &\le410000\,t^{10}e^{-4\pi t}
 \le410000\left(\frac{10}{4\pi e}\right)^{10}<2.
 \end{aligned}
\]
Here \(9430000/23=410000\), and the maximum occurs at \(t=10/(4\pi)\). For the numerical inequalities one can use \(3.14<\pi<22/7\) and the Taylor sums for \(e^{3.14}\) and \(e^{10}\) through degrees \(12\) and \(30\), respectively.

\subsection{The spherical mean near the origin}\label{sec:mean}
Let \(\Omega(s)\) be the average of \(e^{\iu s\omega_1}\) with respect to normalized surface measure on \(S^{23}\). The Fourier transform of surface measure gives
\[
 \Omega(s)=11!(2/s)^{11}J_{11}(s)
 =\sum_{j=0}^{\infty}\frac{11!(-s^2/4)^j}{j!(j+11)!},
 \qquad \Omega(0)=1.
\]
We claim that
\begin{equation}\label{eq:mean}
 \Omega(s)\ge \frac9{10000}(170-s^2)\qquad (s\ge0).
\end{equation}
For \(s\ge16\), the integral representation of the integer-order Bessel function gives \(|J_{11}(s)|\le1\). Thus \(|\Omega(s)|\le11!/8^{11}<9(256-170)/10000\), as required.

For \(0\le s\le16\), let \(x=s^2/256\). The inequality at zero is immediate. For \(x>0\) the terms in the series for \(\Omega\) alternate. From \(j=20\) on, successive absolute values have ratio \(64x/((j+1)(j+12))<1\). The first omitted term is nonnegative, so it suffices to prove positivity on \([0,1]\) of
\[
 p(x)=\sum_{j=0}^{19}\frac{11!(-64x)^j}{j!(j+11)!}
                         -\frac9{10000}(170-256x).
\]
Its degree \(19\) Bernstein coefficients and their successive averages are
\[
 b_\ell^{(0)}=\sum_{j=0}^\ell [x^j]p(x)\frac{\binom{\ell}{j}}{\binom{19}{j}},
 \qquad b_\ell^{(a+1)}=\frac{b_\ell^{(a)}+b_{\ell+1}^{(a)}}2.
\]
For \(0\le a\le19\), rational arithmetic gives
\(b_0^{(a)}, b_{19-a}^{(a)}>1/200\), as checked in \texttt{mean\_bound()}. These are the two boundary columns of the subdivision at \(1/2\). Indeed, by the binomial theorem the Bernstein coefficients of \(p(y/2)\) and \(p((1+y)/2)\) at index \(\ell\) are \(b_0^{(\ell)}\) and \(b_{\ell}^{(19-\ell)}\), respectively. The Bernstein basis is nonnegative and sums to one on \([0,1]\), proving \eqref{eq:mean}.

Finally, \(\widehat f\) is a probability density because \(\widehat f\ge0\) and \(f(0)=1\). For \(\xi\) with this density, Fourier inversion gives
\(f(r)=\E[\Omega(2\pi r|\xi|)]\). By \cite[\S4]{CKMRV},
\[
 f(r)=1-\frac{14347}{5460}r^2+O(r^4).
\]
The second moment of \(\widehat f\) is finite, so we may differentiate twice under the integral. Since \(\Omega(s)=1-s^2/48+O(s^4)\), comparison at zero gives
\[
 \E\big[(2\pi r|\xi|)^2\big]=48\cdot\frac{14347}{5460}r^2<170
 \qquad(r^2\le6/5).
\]
Taking expectations in \eqref{eq:mean} gives \(f(r)>0\) throughout this last interval. This completes the proof of Theorem~\ref{thm:A}.

\section{Equality for positive measures in the plane}\label{sec:measures}

Write \(\Theta=\sum_{\lambda\in\Lambda}\delta_\lambda\) for the counting measure of the triangular lattice. We take Fourier transforms in the sense of tempered distributions, with \(\langle\widehat\mu,\phi\rangle=\langle\mu,\widehat\phi\rangle\). For a positive measure, temperedness is equivalent to polynomial growth of its mass on balls centered at the origin. Put
\[
 \mathbb T=\R/(2\pi\Z),\qquad \mathbb T_6=\R/((\pi/3)\Z).
\]
The rotation of \(\Theta\) by \(\theta\) depends only on the class of \(\theta\) in \(\mathbb T_6\).

\begin{mainthm}\label{thm:B}
Suppose that \(\mu\) and \(\nu=\widehat\mu\) are positive tempered measures on \(\R^2\), with
\[
 \mu(\{0\})=\nu(\{0\})=1,\qquad \mu(\{x:0<|x|<r_2\})=0.
\]
There is a unique probability measure \(\rho\) on \(\mathbb T_6\) such that
\begin{equation}\label{eq:mix}
 \mu=\int_{\mathbb T_6}
   \left(\sum_{\lambda\in\Lambda}\delta_{e^{\iu\theta}\lambda}\right)\dd\rho(\theta).
\end{equation}
Conversely, every such average satisfies the hypotheses.
\end{mainthm}

\subsection{Support and shell masses}
By Poisson summation \(\widehat\Theta\) is the counting measure of \(\Lambda^*\). Fourier transformation commutes with rotations, and the sum of the absolute values of a Schwartz function over a rotated lattice is bounded uniformly in the rotation. We can thus take Fourier transforms under the integral in \eqref{eq:mix}. This proves the converse.

For the forward implication, both measures are even by the conjugate symmetry of the Fourier transform of a real distribution. For every even Schwartz function \(\phi\), Fourier inversion gives
\(\int\phi\dd\mu=\int\widehat\phi\dd\nu\).
Testing with the planar function of Theorem~\ref{thm:A} gives
\[
 1\ge\int f\dd\mu=\int\widehat f\dd\nu\ge1 .
\]
By the strict signs, both measures are supported on the origin and the circles \(C_n=\{x:b|x|^2=n\}\) for \(n\in\M\).

Fix \(n\in\M\). In \eqref{eq:coupled} take \(d_2=0\) and \(d_1\) supported at \(n\) with
\[
 (d_1)_n=\frac{e^{\pi hn}}{Q_n}(1,-D_n).
\]
The first profile divided by \(w\) has value \(e^{\pi hn}\) and derivative \(0\) at \(n\). Thus \(\phi=1\) on \(C_n\) and vanishes on the other shells, while \(\widehat\phi\) vanishes on all shells. The masses at the origin cancel in both differences, giving
\[
 \mu(C_n)-\Theta(C_n)=\int\phi\dd(\mu-\Theta)
 =\int\widehat\phi\dd(\nu-\widehat\Theta)=0.
\]
In particular, \(\mu(C_1)=6\).

\subsection{Angular Fourier coefficients}
For even \(m\ge2\), put \(k=m+1\) and \(P_m(x)=(x_1+\iu x_2)^m\). On the upper half-plane form the series
\[
 \begin{aligned}
 A_\mu(z)&=\int P_m(x)e^{2\pi\iu zb|x|^2}\dd\mu(x)
 =\sum_{n\in\M}a_{\mu,m}(n)e^{2\pi\iu nz},\\
 a_{\mu,m}(n)&=(n/b)^{m/2}\int_{C_n}e^{\iu m\arg x}\dd\mu(x).
 \end{aligned}
\]
Define \(A_\nu\) similarly. Polynomial growth of the measures implies locally uniform absolute convergence. Both functions are holomorphic, periodic of period \(1\), and decay exponentially at infinity.

The Fourier transform of a Gaussian times a harmonic polynomial gives
\begin{equation}\label{eq:fricke}
 A_\nu(z)=\frac{\iu}{(\sqrt3 z)^k}A_\mu\left(-\frac1{3z}\right).
\end{equation}
Indeed, for \(w_0=2bz=\sqrt3z\), the transform of \(e^{\pi\iu w_0|x|^2}\) is
\(\iu w_0^{-1}e^{-\pi\iu|\xi|^2/w_0}\). Applying
\(-(\partial_{\xi_1}+\iu\partial_{\xi_2})/(2\pi\iu)\) to the latter \(m\) times introduces the factor \(P_m(\xi)/w_0^m\), since this operator annihilates \(\xi_1+\iu\xi_2\). Pairing with \(\mu\) gives \eqref{eq:fricke}.

For \(\gamma\in\mathrm{SL}_2(\R)\) with bottom row \((c,d)\), write
\((A|_k\gamma)(z)=(cz+d)^{-k}A(\gamma z)\). Let
\[
 T=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 W=\begin{pmatrix}0&-1/\sqrt3\\\sqrt3&0\end{pmatrix},\quad
 U=WT^{-1}W^{-1}=\begin{pmatrix}1&0\\3&1\end{pmatrix}.
\]
Since \(A_\mu|_kW=-\iu A_\nu\), periodicity of both series gives \(A_\mu|_kT=A_\mu|_kU=A_\mu\).

The matrices \(T,U,-I\) generate \(\Gamma_0(3)\). For a first column \((a,3c)^t\) with \(c\ne0\), left multiplication by a power of \(T\) makes \(|a|\le3|c|/2\), with \(a\ne0\) by coprimality. A power of \(U\) then reduces \(|c|\) to at most \(|a|/2\), hence to at most three quarters of its previous value. Iteration leaves a matrix \(\pm T^j\). The lower right entry modulo \(3\) is multiplicative on this group and equals \(1\) for \(T,U\). Since \(k\) is odd, \(-I\) acts by \(-1\). Thus the character is the nontrivial character \(\chi_{-3}\) modulo \(3\).

There are two cusp classes. For a reduced fraction \(a/c\) with \(3\mid c\), one can complete \((a,c)^t\) to a matrix of \(\Gamma_0(3)\) sending \(\infty\) to \(a/c\). If \(3\nmid c\), choose \(u,v\in\Z\) with \(uc-3va=1\). Then \(\left(\begin{smallmatrix}u&a\\3v&c\end{smallmatrix}\right)\) sends \(0\) to \(a/c\). These classes are distinct by the denominator condition. With \(S_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
\[
 (A_\mu|_k S_0)(z)=3^{-k/2}(A_\mu|_k W)(z/3)
 =-\iu\,3^{-k/2}A_\nu(z/3).
\]
This decays exponentially at infinity. We have proved
\(A_\mu\in S_k(\Gamma_0(3),\chi_{-3})\).

\subsection{Recovery from the first shell}
If an odd prime \(p\equiv2\pmod3\) divides \(j^2+jk+k^2\), then \(p\mid j,k\). Otherwise \(k\) is invertible modulo \(p\), and \(j/k\) has order \(3\) modulo \(p\), contradicting \(3\nmid p-1\). Thus \(\M\) contains no integer divisible by \(p\) exactly once. Applying the Chinese remainder theorem to the squares of any finite set of such primes bounds the upper density of \(\M\) by \(\prod_p(1-1/p+1/p^2)\). As \(s\downarrow1\), the Euler products give
\[
 \log\zeta(s)-\log L(s,\chi_{-3})
 =2\sum_{p\equiv2\ (3)}p^{-s}+O(1).
\]
The left side tends to infinity since \(L(1,\chi_{-3})=\sum_{j\ge0}((3j+1)^{-1}-(3j+2)^{-1})\) is finite and positive. The reciprocals of the indicated primes therefore have divergent sum, so \(\M\) has density zero.

By Serre's lacunarity theorem \cite[Theorem~17(i) and its corollary, p.~181]{Serre}, in the formulation of \cite[\S4, Theorem~3(i)]{GR}, a cusp form of integral weight at least two whose nonzero coefficients have index set of density zero is a linear combination of forms with complex multiplication. Apply this to \(A_\mu\). In the Hecke character description of this subspace \cite[\S4]{GR}, each imaginary quadratic field \(K\), conductor \(\mathfrak f\), and dilation \(z\mapsto\ell z\) must satisfy
\[
 \ell\,|D_K|\,N(\mathfrak f)\mid3 .
\]
Hence \(K=\mathbb Q(\sqrt{-3})\), \(\mathfrak f\) is the unit ideal, and \(\ell=1\). The ring of integers is Euclidean with six units. For a fixed complex embedding the character of infinity type \(m\) must send \((\alpha)\) to \(\alpha^m\). This is well defined exactly when \(6\mid m\), and then it determines the character since all ideals are principal. Conjugating the embedding gives the same series by reindexing the ideals by conjugation. Consequently \(A_\mu=0\) if \(6\nmid m\). If \(6\mid m\), the space of such series has dimension at most one and contains \(A_\Theta\), whose first coefficient is \(6b^{-m/2}\ne0\). In either case the coefficient at \(1\) determines the entire series.

Let \(\eta\) be the image of \(\mu|_{C_1}/6\) under the argument map to \(\mathbb T\). Its odd Fourier coefficients vanish by evenness, and its even coefficients of orders not divisible by \(6\) vanish by the preceding argument and complex conjugation. Uniqueness of Fourier coefficients of finite measures on the circle implies that \(\eta\) is invariant under translation by \(\pi/3\).

Let \(q:\mathbb T\to\mathbb T_6\) be the quotient map and take \(\rho=q_*\eta\). Denote the right side of \eqref{eq:mix} by \(\mu'\). The first shell of \(\Lambda\) is a regular hexagon, so the angular measure of \(\mu'\) on \(C_1\) is the sum of the six translates of \(\eta\) by \(j\pi/3\), namely \(6\eta\). Thus \(A_{\mu'}\) and \(A_\mu\) agree at the first coefficient for every even \(m\ge2\), hence at every coefficient. Together with the shell masses, evenness and conjugation, this identifies every angular Fourier coefficient on each \(C_n\). Therefore \(\mu'=\mu\). Conversely, under \(q\) the normalized first shell of a lattice rotated by \(\theta\) projects to \(\delta_\theta\). Thus any representing measure equals \(q_*\eta\), proving uniqueness in Theorem~\ref{thm:B}.

\section{Shell masses and first moments near equality}\label{sec:stab}

Retain the hypotheses of Theorem~\ref{thm:B} except that \(\nu(\{0\})=1-\delta\). For \(n\in\M\), write \(A_n=\Theta(C_n)\) and \(I_n=[n-1/4,n+1/4]\). Let \(\tau_1=\mu,\ \tau_2=\nu\), and, with \(s=b|x|^2\), define
\[
 M_{i,n}=\int_{s\in I_n}\dd\tau_i(x),\qquad
 T_{i,n}=\int_{s\in I_n}(s-n)\dd\tau_i(x).
\]
These first moments are taken in the scaled squared radius.

\begin{mainthm}\label{thm:C}
We have \(0\le\delta\le1\). There is a constant \(C\), independent of the measures, such that
\[
 \sum_{n\in\M}w(n)\sum_{i=1}^2
 \big(|M_{i,n}-A_n|+|T_{i,n}|\big)\le C\delta .
\]
The integral of \(w(s)\) against \(\mu+\nu\) over \(x\ne0\) with \(s\notin\bigcup_{n\in\M} I_n\) is also at most \(C\delta\).
\end{mainthm}

\begin{proof}
Testing with the planar function \(f\) gives
\[
 \delta=\int_{x\ne0}(-f)\dd\mu+\int_{x\ne0}\widehat f\dd\nu.
\]
Both terms are nonnegative by the gap assumption on \(\mu\) and the signs of the two profiles. Since \(\nu\) is positive, \(0\le\delta\le1\). The lower bounds in Section~\ref{sec:lift} yield
\begin{equation}\label{eq:weighted}
 \int_{x\ne0} w(s)D(s)^2\dd(\mu+\nu)\le C\delta .
\end{equation}
Outside the intervals \(I_n\), \(D(s)\ge1/4\). This proves the second estimate.

Take arbitrary real \(a_{i,n},c_{i,n}\) of absolute value at most \(1\). In Lemma~\ref{lem:interp} prescribe
\[
 u_{i,n}=a_{i,n},\qquad v_{i,n}=c_{i,n}+\pi h a_{i,n}\qquad(n\in\M)
\]
and set the remaining data to zero. Write \(\phi_1=\phi,\ \phi_2=\widehat\phi\), viewed as functions of \(s\). By \eqref{eq:interpolate}, \(|\phi_i(s)|+|\phi_i''(s)|\le Cw(s)\). Since \(w'=-\pi h w\), Taylor expansion on \(I_n\) gives
\[
 \phi_i(s)=w(n)\big(a_{i,n}+c_{i,n}(s-n)\big)+O\big(w(s)(s-n)^2\big).
\]
The error is uniform in the data and in \(n\), since \(w(s)/w(n)\) is bounded above and below by positive constants there.

Substitute these expansions in
\[
 \int\phi\dd(\mu-\Theta)=\int\widehat\phi\dd(\nu-\widehat\Theta).
\]
The origin contributes \(-\delta\widehat\phi(0)=O(\delta)\) on the right and zero on the left. On \(I_n\), \(D(s)=|s-n|\), so \eqref{eq:weighted} controls the remainders as well as the integrals off the intervals away from \(0\). The two lattices have the same shell counts. Consequently
\[
 \sum_{n\in\M}w(n)\sum_{i=1}^2(-1)^{i-1}
 \big(a_{i,n}(M_{i,n}-A_n)+c_{i,n}T_{i,n}\big)=O(\delta).
\]
All sums converge absolutely by temperedness. Take \(a_{i,n}\) and \(c_{i,n}\) to be the signs of \(M_{i,n}-A_n\) and \(T_{i,n}\), respectively, multiplied by \((-1)^{i-1}\). This gives the first estimate.
\end{proof}

The linear dependence on \(\delta\) in the first estimate is sharp. For \(\lambda>1\) consider
\[
 \mu=\sum_{a\in\Lambda}\delta_{\lambda a},\qquad
 \nu=\lambda^{-2}\sum_{\xi\in\Lambda^*}\delta_{\xi/\lambda}.
\]
Poisson summation gives \(\widehat\mu=\nu\), so \(\delta=1-\lambda^{-2}\). For \(\lambda\) sufficiently close to \(1\), only the six dilated shortest vectors contribute to \(T_{1,1}\). Hence \(T_{1,1}=6(\lambda^2-1)=6\lambda^2\delta\), ruling out \(o(\delta)\).

\clearpage
\section*{Computations}
The inverse and sign estimates in Section~\ref{sec:plane} are results of the computer-assisted proof in \cite{OAI}. The accompanying script checks the Bessel bounds in Section~\ref{sec:2d}, the polynomial and exponential estimates in Section~\ref{sec:theta}, and the Bernstein coefficients and second moment in Section~\ref{sec:mean}. The script uses integer and rational arithmetic in the Python standard library. With Python 3.9 or later, run the following command from the source directory.
\begin{center}
\texttt{python3 anc/VerifyShells.py}
\end{center}

\section*{Use of artificial intelligence}
GPT-6.3 Astra supplied the proof presented here. The authors revised and formalized it.

\end{document}